\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,geometry,xcolor,fancyhdr,microtype}
\usepackage[hypertexnames=false]{hyperref}
\definecolor{ink}{HTML}{142F42}
\definecolor{accent}{HTML}{14645C}
\definecolor{soft}{HTML}{4A606C}
\hypersetup{colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,
pdftitle={A reflection construction for the three-dimensional no-three-in-line problem},
pdfauthor={Qizheng Duan}}
\fancypagestyle{first}{\fancyhf{}
\fancyfoot[L]{\footnotesize\sffamily\color{soft}Qizheng Duan}
\fancyfoot[R]{\small\bfseries\sffamily\color{ink}\thepage}}
\newtheoremstyle{pfplain}{8pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{0.5em}{}
\theoremstyle{pfplain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\title{A reflection construction for the three-dimensional no-three-in-line problem}
\author{Qizheng Duan}
\date{}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\bfseries\fontsize{20}{24}\selectfont\color{ink}
A reflection construction for the\\three-dimensional no-three-in-line problem\par}
\vspace{8pt}
\noindent{\sffamily\bfseries\large\color{ink}Qizheng Duan}\hfill
{\sffamily\footnotesize\href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
{\small\noindent School of Future Technology, University of Science and Technology of China\\
No.~96 Jinzhai Road, Baohe District, Hefei, Anhui 230026, China\\
Correspondence: \href{mailto:duanqizheng@mail.ustc.edu.cn}{\texttt{duanqizheng@mail.ustc.edu.cn}}\par}
\vspace{1pt}\noindent{\color{accent}\rule{\linewidth}{0.55pt}}\par\vspace{4pt}
\begingroup\small
\noindent\textbf{Abstract.}
Let \(M(n)\) be the largest number of points in the integer cube of side
\(n\) with no three on a real line. We give a construction proving that
the lower limit of \(M(n)/n^2\) is at least \(23423/21600\). The starting
point is a quadric over a prime field with no affine lines. We lift its
points to a box whose side is about five quarters of the prime. A pair
of lifts of the same residue restricts the possible third point to a
second residue determined by a reflection. Several pairs can exclude
the same physical point. Counting that deletion only once makes it
possible to keep all the pairs at a net gain. We evaluate a lower bound
for this gain by elementary volume calculations. An eight-column table
handles the residues that have eight lifts. A shorter calculation already
gives \(2599/2400\). Both bounds hold along the full sequence of side
lengths and require no computer enumeration.\par
\medskip
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 52C10, Secondary 52C07.\par
\noindent\textbf{Keywords.} No-three-in-line problem, integer grids, discrete geometry, finite fields.\par
\endgroup
\section{A gain from shared deletions}
Write \(M(n)\) for the maximum size of a subset of \(\{0,\ldots,n-1\}^3\)
with no three distinct points collinear over the reals. Spacings along a
line are arbitrary. P\'or and Wood \cite{PW} gave the asymptotic lower
bound \((1-o(1))n^2\). Counting points on the vertical lines gives
\(M(n)\le 2n^2\). A subsequent construction of Rasmussen \cite{R} gives
the lower bound \(113035/104544\) for the normalized lower limit. We
use this specific version as a comparison.

\begin{theorem}\label{thm}
\(\displaystyle \liminf_{n\to\infty} M(n)/n^2\ge 23423/21600
=1.084398148\ldots\).
\end{theorem}

The difference from the comparison value is \(2077/653400\).
We use the line-free surface of Usta \cite{U} in the coordinates of
\textit{CubeDensity} \cite{C}, as in \cite{R}. The choice of lifts is
the point of the argument. For example, if three different diagonals
can be completed by removing the same point, their completion gains
two points. The diagonal tests below act on actual points, since
different lifts of a residue need not block the same line.

\section{The surface and its lifts}
For a large odd prime \(p\), choose \(c\) with \(-c\) a nonsquare in
\(\mathbb F_p\). Put
\[
 Q(x,y,z)=2xy-xz-yz,\qquad S=\{(x,y,z)\in\mathbb F_p^3: Q(x,y,z)=2c\}.
\]
At a fixed \(z\) the equation reads
\((x-z/2)(y-z/2)=c+z^2/4\ne0\). Thus \(|S|=p(p-1)\), and no line
of constant height lies on \(S\). On a line of varying height, \(x\)
and \(y\) are affine in \(z\). If the line were contained in \(S\),
the last identity would factor an irreducible quadratic as a product
of two affine polynomials. Consequently every line meets \(S\) in at
most two points.

Use the shifted lattice
\(\mathbb Z\times(\mathbb Z+\tfrac12)\times(\mathbb Z+\tfrac12)\)
in \([-p/8,9p/8]^3\), reducing half-integers modulo \(p\) by the
inverse of 2. Each coordinate set can be translated into an integer
interval of length \(5p/4+O(1)\). For the rest of the construction
scale the real coordinates by \(8/p\). Our period is 8 and the box is
\([-1,9]^3\). Use representatives in \([-4,4)\), and write
\[
 \mathcal L=(-1,1),\qquad \mathcal H=(-4,-1)\cup(1,4).
\]
A coordinate \(t\in\mathcal L\) has the two lifts \(t,t+8\), with bits 0
and 1 respectively. A coordinate in \(\mathcal H\) has just one lift,
in \((1,7)\). A residue with \(j\) coordinates in \(\mathcal L\) has
\(2^j\) lifts. We call these \(j\) coordinates low.

\par\medskip\noindent{\bfseries\color{ink}Counting residues.}\enspace{}
A fixed polyhedral region of volume \(V\) in a period box contains
\(Vp^2/512+o(p^2)\) points of \(S\), uniformly in the choice of \(c\).
Indeed, the symmetric matrix of \(Q\) has determinant \(1/2\).
For \(a\ne0\) the complete additive character sum for \(aQ\) plus a
linear term has modulus \(p^{3/2}\). Squaring its modulus and summing
first in the initial point for each displacement leaves only the
zero displacement, by nonsingularity. Expanding the indicator of
\(Q=2c\) in additive characters now bounds every nonzero Fourier
coefficient of the unnormalized surface measure by \(p^{3/2}\).
For one interval the sum of absolute values of its normalized Fourier
coefficients is \(O(\log p)\), by the geometric series formula. The
offset by a half-integer changes only phases for a fixed interval of
indices. A box therefore has error \(O(p^{3/2}\log^3p)\) relative to
the density \(|S|/p^3\), up to the rounding of its sides. Approximation
by finite unions of boxes gives the asserted formula.

All tests below are piecewise affine with finitely many pieces.
We omit boundary equalities and, when needed, their finitely many
preimages under the maps used in the tests. These sets have zero
volume. The counting formula makes the cost \(o(p^2)\). In
particular all decisions can be made on open regions, and points at
any exceptional residue can be discarded.

\par\medskip\noindent{\bfseries\color{ink}Reduction to pairs in one fibre.}\enspace{}
The primitive integral direction of a real line through lattice
points is nonzero modulo \(p\). Three collinear points would have
at most two residues in \(S\). They cannot all have the same residue,
since a line varying in a coordinate would require three different
lifts there. The repeated pair has unscaled difference \(pd\) for
some \(d\in\{-1,0,1\}^3\setminus\{0\}\). For an axis or the direction
\((1,1,1)\), \(Q(d)=0\). The restriction along the line is then at most
linear and cannot vanish identically after subtracting \(2c\).
There is no second residue. We will never use a pair along a body
diagonal with mixed signs. It remains to check face diagonals.

\section{Reflections and the selection rule}
For a face diagonal fixing coordinate \(i\), write \(P_i\) for the
second intersection when the two varying coordinates change in the
same direction and \(D_i\) when they change in opposite directions.
At a tangency the map fixes the residue. Expanding \(Q(r+td)=Q(r)\)
gives the following involutions in scaled representatives modulo 8.
\[
\begin{array}{ll}
P_x=(x,x-z,x-y), & D_x=(x,z-3x,y+3x),\\
P_y=(y-z,y,y-x), & D_y=(z-3y,y,x+3y),\\
P_z=(z-y,z-x,z), & D_z=(y+4,x-4,z).
\end{array}
\]
The last involution swaps the field coordinates \(x,y\). Exchanging
integer and half-integer representatives requires a shift by \(p/2\)
before scaling, which accounts for the 4.

A square of lifts has a positive diagonal \(00,11\) and a negative
diagonal \(01,10\). The positive line has fixed difference of the
two moving coordinates and the negative line has fixed sum. If the
low representatives are \(b,d\), these invariants are \(b-d\) and
\(8+b+d\) respectively. They lie in \((-2,2)\) and \((6,10)\).
The fixed coordinate must agree as a real number as well.

\subsection{Zero, one or two low coordinates}
Initially take every lift of a residue with at most one low
coordinate. In a square with two low coordinates take one endpoint
of each diagonal. For the positive diagonal take \(11\) if the fixed
high representative is positive, and \(00\) otherwise. Either
endpoint of the negative diagonal will do.

If completing a diagonal would meet a lift of a different residue
with at most one low coordinate, let the diagonal request removal of
that point. Such a point is unique when it exists. The reflection
fixes the second residue, and a high moving coordinate has only one
lift, fixing the other moving coordinate on the real line. If a
point receives \(m\ge2\) requests, delete it and complete every
requesting diagonal. Leave all other diagonals as they were.
This gains \((m-1)_+=\max(m-1,0)\) at each target. Distinct
diagonals in the same square have disjoint endpoints.

A completed diagonal now has no third selected point on its line.
In particular, a diagonal with another two-low residue as its
reflection cannot have been completed. The fixed coordinate is high,
so a three-low residue cannot be on this line. A pair in a fibre
with only one low coordinate has axis direction. These observations
settle all repeated pairs outside the three-low fibres.

\subsection{Three low coordinates}
Write \(s_i=e_i\), \(t_i=\mathbf 1-e_i\) for corners of the unit cube of
bits, where \(\mathbf 1=111\) and \(\mathbf 0=000\). Call a pair of coordinates
far when their distance exceeds 1. There are zero, one or two far
pairs. The respective volumes in \((-1,1)^3\) are \(4,2,2\).
For zero far pairs integrate over the minimum to get
\(3\int_{-1}^1\min(1,1-x)^2\,dx=4\). For two far pairs choose
the isolated extreme and its sign, obtaining
\(6\int_0^1 a^2\,da=2\).

\par\medskip\noindent{\bfseries\color{ink}One far pair.}\enspace{}
Denote the three coordinate values in decreasing order by \(a,d,b\).
Subscripts on corners or reflections indicate the corresponding axes.
Take
\[
                         \mathbf 0,\quad\mathbf 1,\quad t_a,\quad s_b .
\]
Apart from safe directions the only pairs are the positive diagonals
fixing \(a\) at bit 0 and \(b\) at bit 1. In the coordinate order
\((a,d,b)\), the first reflects to \((a,a-b,a-d)\), a two-low
residue. An obstructing lift must use \(a\) at bit 0, and the
difference on the line forces \(a-d\) at bit 0 as well, since
\((a-b)-(a-d)=d-b\). Its \(00\) corner is absent. Indeed, the high
representative \(a-b\) is positive, and reflecting positively about
this fixed high coordinate gives \((d-b,a-b,-b)\), again two-low.
The positive diagonal was therefore never completed. Negating the
coordinates and interchanging all bits proves the other assertion.
On actual lifts this symmetry is the map \(r\mapsto8\mathbf 1-r\).

\par\medskip\noindent{\bfseries\color{ink}Two far pairs.}\enspace{}
Suppose \(a\) is the isolated maximum, with \(a-b,a-d>1\), and
choose \(\mathbf 0,\mathbf 1,t_a\). The only unsafe pair reflects to a point
with the \(a\)-coordinate at bit 0 and both other coordinates in
\((1,1+a)\). In general a point \((a,h,k)\) with
\(0<a<1\) and \(1<h,k<1+a\) receives two positive requests.
Fixing \(h\), the other two reflected coordinates are \(h-k,h-a\),
both in \((-1,1)\), and their difference gives the required real
line. Fixing \(k\) gives a second request in the same way. This
point has therefore been deleted. Use the reflected choice for an
isolated minimum.

\par\medskip\noindent{\bfseries\color{ink}No far pair.}\enspace{}
Set
\[
 u=(y+z-x)/2,\quad v=(x+z-y)/2,\quad w=(x+y-z)/2 .
\]
Then \((x,y,z)=(v+w,u+w,u+v)\). The three positive reflections
change just the signs of \(u,v,w\), respectively. The present
region is given by
\[
 |u|+|v|<1,\qquad |u|+|w|<1,\qquad |v|+|w|<1.
\]
Indeed each pairwise sum and difference has modulus less than 1.
All eight sign patterns have equal volume. Index them by
\(q={\bf1}_{u>0}+2{\bf1}_{v>0}+4{\bf1}_{w>0}\).
Choose \(t_i,s_j\) using the first two rows of the table. A 1 in
each of the last two rows includes the indicated additional corner.
\[
\begin{array}{c|cccccccc}
q &0&1&2&3&4&5&6&7\\ \hline
i & z&y&x&z&y&x&z&x\\
j & y&z&z&x&x&y&x&z\\
\mathbf 0 &1&1&1&0&0&1&0&1\\
\mathbf 1 &1&1&0&1&1&0&1&0
\end{array}
\]
Every column has \(i\ne j\), so \(t_i,s_j\) are adjacent. No
negative diagonal or mixed body diagonal occurs. For each axis
\(k\), compare columns that differ by the corresponding sign bit.
In the two columns together at most two of the corners labelled
\(\mathbf 0,t_k\) are selected, and the same holds for \(\mathbf 1,s_k\).
For clarity, summing these two counts separately over each
column pair gives the following direct check. Pairs are ordered
by the smaller column index.
\[
 \begin{array}{c|cccc}
 k&\multicolumn{4}{c}{(\text{bit 0 count},\,\text{bit 1 count})}\\\hline
x&(2,2)&(2,2)&(2,2)&(2,2)\\
y&(2,2)&(2,2)&(1,2)&(2,1)\\
z&(2,2)&(2,2)&(2,2)&(2,2)\\
 \end{array}
\]
These tests suffice because a positive diagonal fixes the bit of
coordinate \(k\) and a reflected point on its line must be one of
those same two corner types in the neighbouring column. The eight
columns select 26 points in total. The average multiplicity over
all three-low residues is consequently
\[
 \mu=\tfrac12\cdot\tfrac{26}8+\tfrac14\cdot4+\tfrac14\cdot3=\tfrac{27}8 .
\]

\section{Counting shared deletions}
Let \(G\) be the integral of \((m-1)_+\) over actual targets, so a
one-low residue contributes separately for its two lifts. Residues
with zero, one and two low coordinates have volumes \(216,216,72\)
and initial multiplicities \(1,2,2\). We have constructed
\[
                 \frac{792+8\mu+G}{512}\,p^2+o(p^2)
\]
points. The prime number theorem allows a choice of
\(p\le4(n-2)/5\) with \(p\sim4n/5\), so that the shifted box fits in
the required integer cube for every sufficiently large \(n\).
It follows that
\begin{equation}\label{main}
 \liminf_{n\to\infty}\frac{M(n)}{n^2}\ \ge\ \frac{792+8\mu+G}{800}.
\end{equation}

\subsection{The first bound}
For targets with no low coordinate subtract 4 from each actual
coordinate, writing \(x,y,z\in(-3,3)\). Let \(\lVert t\rVert_8\) denote
the distance to \(8\mathbb Z\). A positive request \(A_i\) occurs
when coordinate \(i\) differs by less than 1 from both others.
The three negative request events, in the same order as \(D_x,D_y,D_z\),
are
\[
\begin{array}{lcl}
 X&:&\lVert z-3x\rVert_8<1,\quad\lVert y+3x\rVert_8<1,\\
 Y&:&\lVert z-3y\rVert_8<1,\quad\lVert x+3y\rVert_8<1,\\
 Z&:&|x|<1,\quad |y|<1.
\end{array}
\]
For example \(D_x\) applied before recentering gives \(z-3x-8\)
and \(y+3x+16\) in the moving coordinates. These tests for reflected
low coordinates suffice on the actual lines. The unshifted difference
at a target lies in \((-6,6)\), and the sum lies in \((2,14)\).
Neither can differ by a nonzero multiple of 8 from its required
value in \((-2,2)\) or \((6,10)\), respectively.

Count the positive requests first and then \(Z,X,Y\), in that order.
Adding an event increases the gain by one exactly where a previous
event has already occurred. Two positive events force all three.
The range is then less than 1, of volume \(3\cdot6-2=16\), giving
gain 32. Inside \(Z\) set \(t=|x-y|\). For \(t<1\) the allowed
\(z\) for a positive event form the union of two intervals of total
length \(2+t\). For \(t>1\) only their intersection contributes,
of length \(2-t\). Thus \(Z\) adds
\[
 2\int_0^1(2-t)(2+t)\,dt+2\int_1^2(2-t)^2\,dt=8.
\]
On \(X\cap Z\), fixing \(x\) gives \(y\)-length
\((2-3|x|)_+\), and \(z\)-length 2 whenever this is positive.
This contributes \(8/3\), as does \(Y\cap Z\). Their overlap is
counted in both increments because \(Z\) has already occurred.

For one-low targets the two positive requests in the isolated
extreme case contribute \(6\int_0^1 a^2\,da=2\), including the
opposite lifts. Hence \(G\ge 32+8+16/3+2=142/3\). With
\(\mu=27/8\), equation~\eqref{main} already gives \(2599/2400\).

\subsection{Three additional contributions}
We need only lower bounds, so it suffices to exhibit additional
regions and to verify that each is chargeable at the indicated
step. Put \(A=A_x\cup A_y\cup A_z\).

\par\medskip\noindent{\bfseries\color{ink}A positive and a negative request outside \(Z\).}\enspace{}
Take
\[
 0<x<1/3,\quad 3x-1<z<0,\quad
                   \max(z-1,-1-3x)<y<-1 .
\]
Then \(X\) and \(A_z\) occur while \(Z\) does not. Indeed
\(x-z<1\), \(z-y<1\), \(-1<z-3x<0\), and \(-1<y+3x<0\).
Including the simultaneous negatives of these coordinates gives
the additional volume
\[
 2\int_0^{1/3}\int_0^{1-3x}\min(t,3x)\,dt\,dx=\frac1{18}
\]
for the \(X\) increment. Interchanging \(x,y\) gives the same
amount for \(Y\). The latter region has \(|x|>1, |y|<1\).

\par\medskip\noindent{\bfseries\color{ink}Two negative requests.}\enspace{}
For an additional \(Y\) increment inside \(X\) use
\[
 3x+y=8m+s+t,\qquad x+3y=8n+s-t,\qquad |s|+|t|<1.
\]
In particular \(x=3m-n+s/4+t/2\), \(y=3n-m+s/4-t/2\) and
\(dx\,dy=\tfrac14\,ds\,dt\). We retain two families of cells.
They are disjoint since \(m,n\) are determined by \(x,y\).
We verify below that they lie outside \(A\cup Z\), so the
\(Y\) increments in them have not yet been counted.

For \(m=n=1\), \(x,y>3/2\), and the common \(z\)-interval below
lies below \(-1/4\). Thus \(Z\) and all positive requests are excluded.
The intervals of radius 1 for \(z\) can be centred
at \(-2+3s/4\pm3t/2\). When \(0\le t<2/3\) the overlap has
length \(2-3t\) before clipping to \((-3,3)\). At the lower boundary
subtract \((-3s/4-3t/2)_+\). The upper endpoint is below 3.
The subtracted part occurs for \(0\le t<1/3\) and \(t-1<s<-2t\).
Exchange \(x,y\) and negate all coordinates to include both signs of
\(t\) and the cell \(m=n=-1\). These factors cancel the Jacobian.
The resulting volume is
\[
 \int_0^{2/3}2(1-t)(2-3t)\,dt
             -\int_0^{1/3}\frac38(1-3t)^2\,dt=\frac{215}{216}.
\]
For \(m=1,n=0\), restrict to \(t=-q\), \(2/3<q<1\).
Then \(x=3+s/4-q/2\) and \(y=-1+s/4+q/2\).
Here \(1<x<3\) and \(x-y=4-q>3\), excluding \(Z\) and \(A\).
Take centres \(1+3s/4-3q/2\) and \(-3+3s/4+3q/2\).
Their intersection has length \(3q-2\) without clipping.
Using the four images under exchange and simultaneous negation gives
\[
                   \int_{2/3}^1 2(1-q)(3q-2)\,dq=\frac1{27}.
\]
The new \(Y\) increment is at least \(223/216\).

\par\medskip\noindent{\bfseries\color{ink}One low coordinate and two negative requests.}\enspace{}
Return to actual coordinates. Take the lift \(z+8\) with \(-1<z<1\),
and set \(x=2+s,\ y=2+t\) with \(s,t>0\),
\(3s+t<1,\ s+3t<1\). Restrict further to
\(-1<z<-1+3\min(s,t)\).
For \(D_x\) the two reflected low coordinates are
\(z-3x+8,\ y+3x-8\). They lie in \((-1,1)\) and their sum is
\(z+y\), as required for a negative diagonal to hit \(z+8,y\).
The \(D_y\) request follows on exchanging \(x,y\). The prior
positive contribution for this upper lift used high coordinates
near 7, so this is new. The volume for the upper lift is
\[
 2\int_0^{1/4}3t\left(\frac{1-t}{3}-t\right)dt=\frac1{48}.
\]
Reflection in the centre of the box gives the same volume at the
lower lift. Combining the three contributions gives
\[
 G\ge\frac{142}{3}+\frac19+\frac{223}{216}+\frac1{24}
 =\frac{1310}{27}.
\]
Equation~\eqref{main} yields
\[
 \frac{792+27+1310/27}{800}=\frac{23423}{21600},
\]
which proves Theorem~\ref{thm}.

\section{Checks and scope}
The calculation has a short independent check. Let \(B_j\) be the
sum of intersection volumes over all \(j\)-subsets of the six
directions, counting actual lifts separately. The identity
\((m-1)_+=\sum_{j=2}^m(-1)^j\binom{m}{j}\) gives the gain.
The optional script \texttt{check\_bound.py} enumerates the relevant
intersections of half-spaces and evaluates volumes as rational numbers.
For the all-high region it gives
\[
 (B_2,B_3,B_4,B_5,B_6)
 =\left(\tfrac{17411}{216},\tfrac{25621}{540},\tfrac{773}{45},
          \tfrac{235}{54},\tfrac{53}{108}\right).
\]
For each of the two lifts with only \(x\) or only \(y\) low the
gain is \(1/3\). With only \(z\) low it is \(17/48\) for each lift.
The script also checks the corner table. These finite checks are
optional and are not used in the asymptotic proof.

\par\medskip\noindent{\bfseries\color{ink}Finite examples.}\enspace{}
The second script, \texttt{check\_lifts.py}, constructs the point sets
directly. It uses doubled integer coordinates and finds the possible
blockers by matching lines, independently of the reflection formulas.
For example, for \(p=7,c=1\) it gives 70 points in a cube of side 9.
For \(p=127,c=60\) it gives 27,052 points in a cube of side 159.
The script checks 48 choices of \((p,c)\), three for each of 16 primes.
It groups points by the cross product with each of the 13 possible
directions of a repeated pair, up to sign. For the 15 cases with
\(p\le19\), it also compares every primitive direction from each point
with those to the remaining points. These examples test the selection
rule and give no claim of optimality for a particular side length.

\par\medskip\noindent{\bfseries\color{ink}Scope.}\enspace{}
The author's public research notes \cite{D} contain the construction
above and further computer-assisted variants. The strongest reported
value there, approximately \(1.0873801956\), depends on extra tables
and an overlap correction. The theorem here is confined to the
hand calculation. It leaves open both the optimal constant and the
existence of the limit.

\section*{Statements and Declarations}
\par\medskip\noindent{\bfseries\color{ink}Funding.}\enspace{}
The author received no funding for this research.

\par\medskip\noindent{\bfseries\color{ink}Competing interests.}\enspace{}
The author has no competing interests to declare.

\par\medskip\noindent{\bfseries\color{ink}Data availability.}\enspace{}
The original construction is available in \cite{D}. The verification
programs and their outputs are supplied in Online Resource~1.

\par\medskip\noindent{\bfseries\color{ink}Online Resource 1.}\enspace{}
Exact rational volume calculations, the corner table check and 48 finite
examples of the reflection construction in the \texttt{anc/} directory of this source archive.
The scripts use only the Python standard library.
Run \texttt{python -ISB check\_bound.py} and
\texttt{python -ISB check\_lifts.py} with Python 3.10 or newer.

\par\medskip\noindent{\bfseries\color{ink}Use of artificial intelligence.}\enspace{}
OpenAI GPT-6.3 Astra assisted with a small portion of the derivations.
OpenAI Codex prepared this English exposition from the original
Chinese proof, reorganized the volume estimates, and assisted with reference checks.
It adapted the rational volume checker, wrote the independent
finite example script and ran both programs.

\end{document}